%% file: powers-v2.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Balanced products in arithmetic progressions and three weights on a fixed determinant},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}

\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}

\newcommand{\cJ}{\mathcal J}

\newcommand{\cR}{\mathcal R}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\wt}{\widetilde}

\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}

\newcommand{\T}{\mathbb T}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\les}{\mathrel{\ll_{\log}}}
\newcommand{\ph}{\varphi}
\newcommand{\Gowers}{\mathrm U}
\newcommand{\cc}{\mathcal C}

\newcommand{\lie}{\mathfrak g}
\newcommand{\hor}{\mathfrak a}
\newcommand{\Lip}{\mathrm{Lip}}

\newcommand{\ad}{\operatorname{adj}}
\newcommand{\cond}{\operatorname{cond}}

\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Balanced products in arithmetic progressions\\[3pt]
and three weights on a fixed determinant\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $f$ and $g$ be arbitrary complex sequences on $(Y,2Y]$ with
$\sum |f|^2,\sum |g|^2\le Y$. For some absolute $c>0$, put
$B=\exp((\log Y)^c)$. We estimate the sum of $f(m)g(n)$ on
$mn\equiv a\bmod q$, for $a$ fixed and nonzero. After subtracting
the contribution of characters of conductor at most $Y^{1/1000}$,
the absolute errors sum to $O_A(Y^2/B^A)$ over all $q\le YB$
coprime to $a$, for each fixed $A>0$. We also give a mean
square estimate and allow a choice of classes of small rational
height.

We deduce a quantitative inverse theorem for three weights on
$mn-qr=a$. As another consequence, the sum of
$(\log m)(\log n)(\log q)$ over the positive solutions with
all entries at most $Y$ and $m,n,q$ prime is
$2Y^2+O_{a,A}(Y^2/(\log Y)^A)$.

We apply the inverse theorem for the Gowers norm of order seven to
a dual function. A second use of the arithmetic argument gives
eight linear forms on the plane. Two primes in the construction
ensure that certain signed sums of powers of these forms never
vanish identically in the degrees needed. A theorem of Leng on
vertical characters then lowers the nilpotency class of the
one-variable test. At the last step only short periods remain.
\end{abstract}
\tableofcontents
\clearpage
\input{question}
\input{transfer}
\input{paired}
\input{integral}
\input{descent}
\Needspace{6\baselineskip}
\input{characters}
\input{inverse}
\input{references}
\end{document}

%% file: question.tex
\section{How much structure must a weight have?}\label{sec:question}

Suppose that $Y<m,n\le 2Y$ and $Y<q\le 2Y$. For each $m$
there is at most one $n$ such that
\[
                            mn\equiv 1\bmod q.
\]
How accurately can we predict the sum of $f(m)g(n)$ over these
pairs, on average over $q$? The sequences are fixed across all
the moduli. They need have no specified size at individual points.

Even for weights of modulus at most one, a prediction using only
the two averages on the units can fail. Take for both weights
the nonprincipal character modulo three. If $3\mid q$, every
pair has weight one. Yet the sum of either weight on the
units in the dyad is $O(\tau(q))$, by inclusion and exclusion
and the bounded partial sums of this character. The number of
pairs is at least $\ph(q)-2(q-\lfloor Y\rfloor)$, since each
interval omits at most $q-\lfloor Y\rfloor$ classes. Summing
over multiples of three in $(Y,(1+\eta)Y]$ for a small fixed
$\eta>0$ gives $\gg_\eta Y^2$ pairs, by the mean value of
$\ph(q)/q$ on these multiples. Thus small conductors must enter
the answer.
We shall show that their contribution suffices to within an error
smaller than any logarithmic fraction of $Y^2$, even when the
error is taken in absolute value for each modulus.

\subsect{The estimate}
Write $m\sim M$ for $M<m\le 2M$, $[Y]=[1,Y]\cap\Z$ and
$e(x)=\exp(2\pi i x)$, $e_d(x)=e(x/d)$. Characters vanish
off the units. For $b$ a unit modulo $q$ put
\[
 P_{q,W}(k;b)=\frac{1}{\ph(q)}
      \sum_{\substack{\chi\bmod q\\ \cond\chi\le W}}
                       \chi(k)\ov{\chi(b)},\qquad
 \cR_q(B)=\{a\ov d\bmod q: 1\le |a|,d\le B,\ (ad,q)=1\}.
\]
Here $1\le |a|\le B$ and $1\le d\le B$ are integer conditions
and $\ov d$ denotes a modular inverse.

Let $f,g$ be complex sequences on $m\sim M,n\sim N$,
respectively. All $\ell^2$ norms use counting measure. For each
$q$ we allow a separate choice of intervals on $m,n,mn$.
More generally, fix a finite set $\mathcal E\subset\Z^2$ and let
$\cJ$ consist of all restrictions of the form
$m^i n^j\in I_{ij}$ for $(i,j)\in\mathcal E$, where each
$I_{ij}$ is an arbitrary interval. Write
\begin{equation}\label{eq:Dq}
 D_q=\max_{\substack{b\in\cR_q(B)\\J\in\cJ}}
 \abs{\sum_{(m,n)\in J} f(m)g(n)
       \big(\ind_{mn\equiv b\bmod q}-P_{q,W}(mn;b)\big)}.
\end{equation}

\begin{thm}\label{th:main}
There is an absolute $c>0$ such that for $Y\ge3$,
\begin{equation}\label{eq:range}
      B=\exp((\log Y)^c),\qquad W=Y^{1/1000},\qquad
                   Y/B\le M,N\le YB,
\end{equation}
and every fixed $A>0$ we have
\begin{equation}\label{eq:L2}
     \sum_{q\le YB} D_q+
       \left(\sum_{q\le YB} q D_q^2\right)^{1/2}
        \ll_{A,\mathcal E} B^{-A}\sqrt{MN}\,\norm f_2\norm g_2 .
\end{equation}
\end{thm}

For instance, on $q\sim Q$ with $2Q\le YB$ we have
\[
  \sum_{q\sim Q}|\gamma(q)|D_q \ll_{A,\mathcal E}
     B^{-A}\sqrt{MN/Q}\,\norm f_2\norm g_2\norm\gamma_2 .
\]
When $M=N=Y$, the range extends above $\sqrt{MN}$ by the
factor $\exp((\tfrac12\log(MN))^c)$. The gain in range and
the saving are both subpolynomial.

Normalize $\norm f_2\le\sqrt M$ and $\norm g_2\le\sqrt N$.
We say that $f$ satisfies the interval Siegel--Walfisz condition
if for every $C,L>0$, all nonprincipal primitive $\chi$
of conductor at most $(\log Y)^C$, all positive
$h\le(\log Y)^C$ and every interval $I$,
\begin{equation}\label{eq:sw}
       \abs{\sum_{m\in I,\ h\mid m} f(m)\chi(m)}
                        \ll_{C,L} M(\log Y)^{-L}.
\end{equation}
Use the analogous definition on the other variable.

\begin{cor}\label{cor:sw}
In \eqref{eq:range}, with this normalization, suppose either
coefficient satisfies \eqref{eq:sw}. Then with
$\ind_{(mn,q)=1}/\ph(q)$ in place of $P_{q,W}(mn;b)$
the left side of \eqref{eq:L2} is $\ll_{A,\mathcal E}
MN(\log Y)^{-A}$ for each $A>0$. The constant also depends on
those in the hypothesis.
\end{cor}

\subsect{A determinant with one unrestricted entry}
Given an integer $a\ne0$, consider
\begin{equation}\label{eq:detcount}
 T_a(f,g,h)=\frac1{Y^2}
       \sum_{\substack{m,n,q,r\in[Y]\\mn-qr=a}} f(m)g(n)h(q).
\end{equation}
A non-negligible value forces all three weights to have an
additive bias on the original scale.

\begin{thm}\label{th:inverse}
For some absolute $c_1>0$ the following holds for each fixed
$a\ne0$ and all sufficiently large $Y$ in terms of $a$.
Let $f,g,h$ on $[Y]$ be bounded in modulus by one and suppose
\[
       |T_a(f,g,h)|\ge\delta,\qquad
       \exp(-(\log Y)^{c_1})\le\delta\le1/2 .
\]
Then there is a positive integer $l\le\delta^{-C_a}$ such
that for each $w\in\{f,g,h\}$ there is an interval $I_w$ and
a class $b_w\bmod l$ with
\[
        \abs{\sum_{\substack{j\in[Y]\cap I_w\\ j\equiv b_w\bmod l}} w(j)}
                        \ge Y\delta^{C_a}.
\]
Here $C_a$ depends only on $a$.
\end{thm}

For example, let $A_1,A_2,A_3\subset[Y]$ have densities
$\alpha_1,\alpha_2,\alpha_3$. Suppose that for each set the
sum of $\ind_{A_i}-\alpha_i$ is $o(Y)$ on every interval
in every fixed residue class, uniformly over intervals.
Then the proportion of matrices in \eqref{eq:detcount} with
$m\in A_1,n\in A_2,q\in A_3$ is
$\alpha_1\alpha_2\alpha_3+o(1)$. The sets may be equal.
For prime entries we have a different conclusion since small
residue classes have a strong influence.

\begin{cor}\label{cor:three}
For each fixed $a\ne0$ and every $A>0$,
\[
   \sum_{\substack{p_1,p_2,p_3,r\in[Y]\\ p_1p_2-p_3r=a}}
           (\log p_1)(\log p_2)(\log p_3)
           =2Y^2+O_{a,A}\big(Y^2(\log Y)^{-A}\big),
\]
where $p_i$ are primes and $r$ runs over all positive integers
up to $Y$. Without the logarithmic weights the count is
\[
             \frac{Y^2}{(\log Y)^3}
              \left(2+\frac{9}{\log Y}
                             +O_a((\log Y)^{-2})\right).
\]
\end{cor}

The constant has a direct interpretation. Modulo any prime
power, once the three units have been chosen there is exactly
one possible fourth entry, for every $a$. Over the reals a
choice $p_3\simeq tY$ leaves the region $xy\le t$ in the unit
square for $(p_1/Y,p_2/Y)$. Its area is $t(1-\log t)$.
With the factor $1/t$ for the progression the integral is
$\int_0^1(1-\log t)\dd t=2$. Section~\ref{sec:inverse} proves
both determinant applications. Imposing primality also on $r$
would require a different estimate.
\subsect{Comparison and method}
The classical dispersion method already allows two unknown
coefficients. The point here is the relation between their lengths
and the modulus. For example, with $X=MN$ the range in
Fouvry and Radziwi\l\l{} \cite[Theorem~1]{FRbalance} has upper
endpoint $NX^{-\eps}$. The more recent estimates of
Wright \cite[Theorem~2.2]{WrightII}, Dong, Robles and Zeindler
\cite[Theorem~1.5 and (1.12)]{DRZ} and Arzeno
\cite[Theorem~1.7]{Arzeno} also require an upper bound of
the form $NX^{-\sigma}$ with $\sigma>0$.
The results on unbalanced convolutions
in \cite{FR} reach larger exponents for semiprimes taken as a
whole. They need not give a saving relative to the population
in two specified dyads at $\sqrt X$. For the significance of
the factorization of $q$, compare the Type~II estimate in
Li \cite[Theorem~1.3]{LiMulti}. For the choice of class,
\cite{Sampling} allows all reduced classes for products of
unequal lengths with the longer length exceeding $q$ by a power.
Theorem~\ref{th:main} covers equal lengths and arbitrary moduli
in its range, with a much shorter list of classes than required
for the analogous problem with the Elliott--Halberstam
maximum \cite{EH}.

For lengths separated by a small fixed power and primes in
the longer variable, \cite[Theorem~1.1]{Stepwise} allows a
maximum over all reduced classes, with the absolute value
taken separately for each integer in the shorter variable.
At equal lengths \cite[Theorem~1.1]{Slopes} assumes
\[
             \int_0^1\abs{\sum_{m\sim M}f(m)e(-m\theta)}
                              \dd\theta\le X^{0.0001}
\]
on one weight, and \cite[Theorem~1.2]{Column} treats a
coefficient which is itself a convolution of two sequences on
polynomial scales. Both results go beyond $\sqrt X$ by a fixed
power of $X$. Here we remove the two structural restrictions
in a narrower range around $\sqrt X$. The present proof is
independent of the bilinear estimate of Pei
\cite[Theorem~1.2]{Pei} used in \cite{Column}.

For comparison with Theorem~\ref{th:inverse}, Thrubwell
\cite[p.~3]{Thrubwell} announces a Mellin inverse theorem
for \emph{four} functions at determinant one, with proof in a
separate manuscript. This is a more general choice of weights.
The identity $mn/(qr)=1+a/(qr)$ explains why rapidly varying
powers of the arguments can occur together in such a statement.
Indeed, on $q,r\asymp Y$ the product
$m^{it}n^{it}q^{-it}r^{-it}$ differs from one by
$O_a(|t|/Y^2)$. With the fourth function identically one
there is no $r^{-it}$ to cancel the variation of $r^{it}$.
We give an independent proof with an explicit range for $\delta$ and polynomial dependence
on $1/\delta$ for progressions, at any fixed nonzero determinant.

Our starting point is the amplification of Duke, Friedlander and
Iwaniec \cite{DFIfr}, as described in
\cite[Section~1.3]{PascadiFractions}, and its use for products
in \cite{Tables,Column}. We retain the two integer columns of
\cite[Sections~2 and 3]{Column} and the lattice construction
of \cite[Section~4.1]{Thrubwell}. To see the extra information
we need, consider a test $F(n)=e(\theta n^2)$. After repeated
squaring we will have a product of eight values of $F$, some
conjugated, at linear forms $\nu_i$ on a common plane. The
phase involves
\[
                        \theta\sum_i\epsilon_i\nu_i^2 ,
                \qquad \epsilon_i\in\{1,-1\}.
\]
Distinct directions alone do not ensure oscillation. For
example $x^2+y^2$ also equals
$((3x+4y)/5)^2+((4x-3y)/5)^2$. If the signed sum of squares is
a nonzero rational polynomial of small height, a large average
instead puts a strong rational constraint on $\theta$.

We arrange such nonvanishing simultaneously for powers one
through 36. Section~\ref{sec:paired} finds a prime dividing
exactly one denominator. Section~\ref{sec:integral} keeps the
resulting inequalities between polynomials when the number of
forms doubles. To use them for an arbitrary weight, we first
apply the inverse theorem of Leng, Sah and Sawhney \cite{LSS}
to a function dual to the discrepancy. We can then repeat
the arithmetic argument on a single vertical component of a
nilsequence. Theorem~4 of Leng \cite{Leng} takes the place of
the quadratic phase calculation. Section~\ref{sec:descent}
shows why a constraint on eight copies lowers the nilpotency
class on the original sequence. The two uses of the arithmetic
argument, at different scales, are organized in
Section~\ref{sec:transfer}.

%% file: transfer.tex
\section{A dual function and two uses of the same count}\label{sec:transfer}

In this section we reduce the problem for one dyadic interval of
moduli to three propositions. We state them in the order in which
the proof uses them. All three are proved below.

\subsect{One interval of moduli}
Take $A_0\ge1$ fixed and suppose that
\begin{equation}\label{eq:E0}
  \log Y\le E_0,\qquad (\log E_0)^{C(A_0)}\le\log Y,\qquad
  Y/E_0\le M,N,Q\le YE_0,\qquad 1\le |a|\le E_0.
\end{equation}
We will prove, for a sufficiently large $C(A_0)$,
\begin{equation}\label{eq:basic}
 \abs{\sum_{m,n,q} F(m)\xi_n\gamma_q
   \big(\ind_{mn\equiv a\bmod q}-P_{q,W}(mn;a)\big)}
                 \ll_{A_0} Y^2 E_0^{-A_0},\qquad W=Y^{1/1000}.
\end{equation}
The three weights have modulus at most one, the indices run
over $m\sim M,n\sim N,q\sim Q$ and $(q,a)=1$. Denote the
sum with the indicator alone by $S(F)$, and with the projection
alone by $P(F)$. In both sums we allow an additional interval
condition on $m$ by restriction of $F$.

Here is the quantitative convention for this reduction. A
quantity is called bounded at \emph{quasipolynomial cost}
if it is at most
\[
                        \exp((\log E_0)^{O_{A_0}(1)}).
\]
We write $K$ for a bound of this type, allowed to increase in
the argument. Dimensions will be at most $(\log E_0)^{O_{A_0}(1)}$.
In particular a fixed number of operations replacing $K$ by
$K^{(1+d)^{O(1)}}$ for such dimensions $d$ are permitted.
We take $C(A_0)$ after fixing the exponents in all these bounds.
Any $K$ actually used, including fixed powers needed to meet
the size assumptions of the propositions, may thus be taken
less than $Y^{1/10^6}$ for large $Y$.

\subsect{The uncentred count}
For a sign $\epsilon_i$ write $\cc_i$ for conjugation when
$\epsilon_i=-1$ and the identity otherwise. Use the maximum of
absolute numerator and positive denominator in lowest terms for
rational height, and the maximum of the coefficient heights for
forms. We use Euclidean length on real vectors.

\begin{prop}\label{pr:extract}
Fix $J\ge1$. Suppose
\[
   \log Y\le E,\qquad E^{C_J}\le Y,\qquad
   M,N,Q\in[Y/E,YE],\qquad 1\le |a|\le E
\]
for a sufficiently large constant $C_J$. Let $F,\xi,\gamma$
be $1$-bounded, with $F$ restricted to an interval
$I\subset(M,2M]$. If $|S(F)|\ge Y^2/E$, there are eight
rational homogeneous linear forms $\nu_i$ on the plane with
pairwise distinct directions and four signs of each kind with
\begin{align}
  &\sum_{i=1}^8\epsilon_i\nu_i^h\ne0 \quad (1\le h\le J)
               \quad\text{as polynomials},\label{eq:powers}\\
  &\abs{\E_{z\in[T]^2}\prod_{i=1}^8
          \cc_i F\big(\nu_i(u z+b)\big)}\ge 1/H .\label{eq:8forms}
\end{align}
Here $H=E^{O_J(1)}$, the heights are at most $H$,
$1\le u\le H$, $Y/H\le T\le YH$ are integers, $b\in\Z^2$,
$\norm b\le YH$ and all the arguments in \eqref{eq:8forms}
are integers in $I$.
\end{prop}

First use only the distinct directions. Extend $F$ by zero to
the group $\F_{P_0}$ via the centred representatives, with $P_0$
a prime in $[100YE,200YE]$. Use the norm
\[
  \norm F_{\Gowers^j}^{2^j}
    =\E_{x,h_1,\ldots,h_j}
       \prod_{\omega\in\{0,1\}^j}
          \cc^{|\omega|}F(x+\omega\cdot h)
\]
where $\cc$ is conjugation. Under the hypotheses of
Proposition~\ref{pr:extract} we have
\begin{equation}\label{eq:U7}
                  \norm F_{\Gowers^7(\F_{P_0})}\ge E^{-O_J(1)}.
\end{equation}
Indeed, for $C_J$ sufficiently large, $u$ and the nonzero
two-row minors are invertible modulo $P_0$, as are all
denominators. Partition each interval $[T]$ into $O(H)$
intervals of length at most $P_0$. Fourier expansion of their
images in $\F_{P_0}$ costs $O(\log P_0)$ per coordinate in
total absolute coefficient mass by a geometric sum. Since
$T\ge Y/H$, some complete average twisted by a character
of the plane has modulus at least $E^{-O_J(1)}$. Here the
loss in passing from the box average to group averages is
at most $O(H^2(P_0/T)^2\log^2 P_0)$, including the partition. Absorb this
character into two factors other than the first using the
independence of their linear parts. Average a translation
in the kernel of the second linear part and use Cauchy's
inequality to remove the second factor. Repeat with the next
six kernels. Each kernel maps bijectively to the field under
the first linear part, giving the seven independent increments
in \eqref{eq:U7}. Constant terms are harmless by translation.

\subsect{What a large projection detects}
We record the large sieve estimate with no logarithmic loss.
For $d$ a conductor write $q=dj$. For any $f,g$ on the given
dyads and $D\ge1$ we have
\begin{align}
 &\sum_{q\sim Q}\frac1{\ph(q)}
   \sum_{\substack{\chi\bmod q\\D\le\cond\chi<2D}}
      \abs{\sum_m f(m)\chi(m)}\abs{\sum_n g(n)\chi(n)}
   \nonumber\\
 &\hspace{35mm}\ll
     \frac{\sqrt{(M+D^2)(N+D^2)}}D\norm f_2\norm g_2 .
                                                   \label{eq:ls}
\end{align}
Insert $(m,j)=(n,j)=1$ in the two sums and use the primitive
characters modulo $d$. For fixed $j$ apply
$1/\ph(dj)\le1/(\ph(d)\ph(j))$, Cauchy's inequality and the
multiplicative large sieve with weight $d/\ph(d)$
\cite[Chapter~7]{IK}. This gives the right side divided by
$\ph(j)$. The possible $j$ lie in an interval of ratio at most
four and $\sum_j1/\ph(j)\ll1$ there, by
$q/\ph(q)=\sum_{l\mid q}\mu^2(l)/\ph(l)$.
In particular, for $D\le W$ and $1$-bounded weights the bound
is $O(MN/D)$.

If $|P(F)|\ge Y^2/K$ then for a possibly increased $K$ we have
\begin{equation}\label{eq:AP}
              \abs{\sum_{m\in\mathcal P} F(m)}\ge Y/K
\end{equation}
on a progression $\mathcal P$ of step at most $K$ inside the
interval of $m$. In fact, \eqref{eq:ls} allows us to keep
$d\le D_1$ at quasipolynomial cost, summing the remaining
dyads geometrically. Open coprimality to $q$ in the first
character sum by M\"obius inversion. The cost of the divisors
$l>H_1$ is
\[
      \ll MN D_1^2\sum_{l>H_1}\frac{1}{l\ph(l)}
         \ll MN D_1^2 H_1^{-1/2},
\]
since $\sum_{q\sim Q,\ l\mid q}1/\ph(q)\ll1/\ph(l)$.
Choose $H_1$ sufficiently large at the same type of cost.
Expand each primitive character on its $d$ classes. Every
intersection with $l\mid m$ is a progression of step at most
$d l$ or empty. The trivial bound $O(N)$ for the other sum
and $\sum_{q\sim Q}1/\ph(q)\ll1$ prove \eqref{eq:AP}.
For polynomial initial cost $K=E_0^{O_{A_0}(1)}$ this whole
argument has polynomial cost.
\subsect{Where to apply the inverse theorem}
Keep $\xi,\gamma$ fixed and put
\[
  \cD(m)=\frac{\ind_{m\sim M}}Y
      \sum_{\substack{n\sim N,\ q\sim Q\\(q,a)=1}}
      \xi_n\gamma_q\big(\ind_{mn\equiv a\bmod q}
                                  -P_{q,W}(mn;a)\big),\qquad
  \mathcal L(F)=\frac1Y\sum_m F(m)\cD(m).
\]
We have
\begin{equation}\label{eq:Dmax}
                       \norm{\cD}_\infty\le E_0^{O(1)} .
\end{equation}
For the indicator count $O(1+N/q)$ choices of $n$. For the
projection use the proof of \eqref{eq:ls} with a single $m$
and the trivial bound one for its character value. The first
large sieve factor can then be replaced by
$(\sum_{d\sim D}d)^{1/2}\ll D$, and the second is $O(N)$.
Sum over $O(\log Y)$ conductor intervals and divide by $Y$.
In particular we do not pay $W$ in this bound.

Suppose that the left side of \eqref{eq:basic} exceeds
$Y^2 E_0^{-A_0}$. Then $\sum_m|\cD(m)|\ge Y E_0^{-A_0}$.
Take
\[
                  F_0=\ov{\cD}/\norm\cD_\infty.
\]
By Cauchy's inequality,
$\mathcal L(F_0)\ge E_0^{-O_{A_0}(1)}$.
Either $|S(F_0)|$ or $|P(F_0)|$ is at least
$Y^2 E_0^{-O_{A_0}(1)}$. In the first case apply
\eqref{eq:U7} with $J=36$ and $E=E_0^{O_{A_0}(1)}$ sufficiently
large. In the second, \eqref{eq:AP} gives a Fourier coefficient
of modulus at least $E_0^{-O_{A_0}(1)}$ on the same kind of
group, with the Fourier transform normalized by $1/P_0$.
Indeed a progression of this length and step has Fourier
$\ell^1$ norm $O(\log P_0)$ by dilation and the geometric sum.
The coefficient is bounded by the $\Gowers^2$ norm and hence by
the $\Gowers^7$ norm.

Put $Z=\lceil2M\rceil$. In either case
\[
                         \norm{F_0}_{\Gowers^7[Z]}
                                  \ge E_0^{-O_{A_0}(1)} .
\]
This norm divides the group norm by that of $\ind_{[Z]}$,
which is at most one, and $P_0\ge14Z$. Apply
\cite[Theorem~1.2]{LSS} to $F_0$. Conjugating the test if
necessary and using $\norm\cD_\infty\ge
E_0^{-O_{A_0}(1)}$, we obtain
\begin{equation}\label{eq:duality}
    |\mathcal L(f)|\ge1/K,\qquad
          f(m)=\Phi(g(m)\Gamma)
\end{equation}
with $f$ a polynomial nilsequence of degree at most six.
The nilmanifold has dimension at most $(\log E_0)^{O_{A_0}(1)}$.
Its complexity and $\norm\Phi_{\Lip}$ are at most $K$.
We need just this one application of the inverse theorem. A
correlation of the original coefficient $F$ with a nilsequence
would give no immediate reason for the nilsequence itself to
satisfy \eqref{eq:duality}.

\subsect{A decrease in nilpotency class}
We give the precise conventions in Section~\ref{sec:descent}.
Here $G_{(s)}$ denotes the last nonzero group of the lower
central series of $G$. A function of vertical frequency $\zeta$
satisfies $\Phi(tx)=e(\zeta(t))\Phi(x)$ for $t\in G_{(s)}$.
The degree of the filtration and the nilpotency class $s$
need not be equal.

\begin{prop}\label{pr:lower}
Fix $k\ge1$. Let $f(n)=\Phi(g(n)\Gamma)$ be a polynomial
nilsequence of degree at most $k$, dimension $d$ and
nilpotency class $s\ge1$, with a vertical frequency. Let
$D\ge2$ bound its complexity, the Lipschitz norm including
the supremum norm, and the size of the frequency. Take at
most eight homogeneous rational linear forms on $\Q^t$,
$t=1$ or $2$, and signs as in the convention before
Proposition~\ref{pr:extract}, with arbitrary numbers of each sign.
Suppose
\begin{equation}\label{eq:crit}
    \sum_i\epsilon_i\nu_i^h\ne0\quad(1\le h\le ks),\qquad
    \abs{\E_{z\in[T]^t}\prod_i\cc_i f(\nu_i(u z+b))}\ge 1/D .
\end{equation}
Require the size and integrality conditions of
Proposition~\ref{pr:extract} with $D$ in place of $H$, in
dimension $t$, omitting the interval condition. Write
$K_1=D^{O_k((1+d)^{O_k(1)})}$ and suppose $Y\ge K_1$
with sufficiently large constants.

On $[\lceil DY\rceil]$ we can approximate $f$, uniformly to
within $1/D$, by a sum of at most $K_1$ nilsequences of class
at most $s-1$, each restricted to an interval in a residue
class of modulus at most $K_1$. Their degrees are at most $k$,
their dimensions at most $d$, their complexities and Lipschitz
norms at most $K_1$. Class zero means a constant.
\end{prop}

The terminal estimate, proved in Section~\ref{sec:characters},
is the following.
\begin{prop}\label{pr:terminal}
If $Y^{1-10^{-6}}\le M,N,Q\le Y^{1+10^{-6}}$,
$1\le |a|,d\le Y^{10^{-6}}$, $h$ is integral and $I$ is an
interval, then
\[
            |\mathcal L(\ind_I(m)e_d(hm))|\ll Y^{-1/2000}.
\]
\end{prop}

Return to \eqref{eq:duality}, allowing an extra interval on
$m$. Suppose the class is positive. Approximate $\Phi$
uniformly by vertical components using \cite[Lemma~A.6]{Leng}.
The number of components, their Lipschitz norms and the
frequencies have quasipolynomial cost at the precision
$1/(4K(1+2E_0)\max(1,\norm\cD_\infty))$. Thus one component,
after division by a constant to make it $1$-bounded, still
has correlation at least $1/K$ in absolute value after increasing
$K$. Denote this component on the sequence by $f$ again.

If the count with this component has modulus at least
$Y^2/(2K)$, apply Proposition~\ref{pr:extract} again, this
time with $J=36$ and $E\ge2K$ sufficiently large. All arguments
in \eqref{eq:8forms} are in the interval where the weight is
exactly $f$. Thus \eqref{eq:crit} holds, since $ks\le36$.
If instead the projection is large, \eqref{eq:AP} gives
\eqref{eq:crit} with one form $\nu_1(z)=z$. The progression
has length at least $Y/K$ after enlarging $K$, since the
weight is $1$-bounded. Its first term and step also give the
required bounds on the shift and dilation.

Apply Proposition~\ref{pr:lower} with $D$ of quasipolynomial
cost chosen large enough to cover the whole dyad and to retain
at least half the correlation. Extract one term and intersect
its interval with the earlier one. Open its congruence by
additive characters, of total coefficient mass one. If the
class is still positive we can absorb one selected character
by a circle factor with linear orbit $m\mapsto hm/d\bmod1$.
This adds at most one to the dimension and preserves the
upper bound on the new class. If the class is zero we have
only a rational phase times a constant on an interval.
Here we have selected the vertical frequency \emph{before}
forming \eqref{eq:8forms}. Expanding independently at the
eight positions would have lost the common frequency needed
in \eqref{eq:crit}.

There are at most six decreases. The final rational phase on
an interval has correlation at least $1/K$ and denominator
at most $K$, contrary to Proposition~\ref{pr:terminal}.
This proves \eqref{eq:basic} subject to the three propositions.
\subsect{Why a polynomial correlation alone would not suffice}
Gao \cite[Theorem~1.1]{GaoCyclic} gives a cyclic inverse
statement with polynomial correlation, a normalized Lipschitz
test and polylogarithmic dimension. The dependence on dimension
in the descent matters if one seeks a power saving in $Y$.
In fact the correlation conclusion by itself can carry no
information at a power scale, even on a torus.

For integers $N,r\ge2$ put $d=\lceil\log_r N\rceil$ and
$\alpha=(1,r,\ldots,r^{d-1})/N$ in $\T^d=(\R/\Z)^d$ with the
maximum metric. The points $n\alpha$ for $n\bmod N$ have
mutual distances at least $1/(2r)$. For nonzero
$h\bmod N$ set $\lambda=\norm{h/N}_{\R/\Z}$ and take the
first $i\ge0$ with $r^i\lambda\ge1/(2r)$. Then $i<d$ and
$r^i\lambda\le1/2$. For arbitrary $|a(n)|=1$ the function
\[
  \Phi(x)=\sum_{n\bmod N}\frac{a(n)}{8r}
               (1-4r\,\mathrm{dist}(x,n\alpha))_+
\]
has $\norm\Phi_{\Lip}\le1$ and $\Phi(n\alpha)=a(n)/(8r)$.
Indeed, for points in two different open balls of radius
$1/(4r)$ the sum of their distances to the respective
boundaries is at most their mutual distance. Taking
$r=\lceil N^\eps\rceil$ thus gives correlation $1/(8r)$
for every such sequence in dimension at most $\lceil1/\eps\rceil$.

%% file: paired.tex
\section{Four forms and a prime in one denominator}\label{sec:paired}

We begin the proof of Proposition~\ref{pr:extract}. In this
section choose
\[
                        L=E^{C_0},\qquad H=L^{1/1000}
\]
with $C_0$ a sufficiently large absolute constant. In particular
$|a|\le E\le H$. We take $Y$ larger than a sufficiently large
fixed power of $L$, as permitted in the proposition. Write
$A\les B$ for $A\ll B(\log Y)^{O(1)}$. All losses implicit
here are fixed before choosing $C_0$. The distinction from
$Y^{o(1)}$ is material even when $E$ is a power of $\log Y$.

We prove that if $|S(F)|\ge Y^2/E$, there is a sum
\begin{equation}\label{eq:four}
       \abs{\sum_{\det(B,X)=D}W_0(B,X)
                 \prod_{i=1}^4\cc_i F(\lambda_i(B))}
                              \ge Y^2 L^{-O(1)}
\end{equation}
on integral columns, with the following properties.
\begin{itemize}
\item $D$ is a nonzero integer, $|D|\le L^{O(1)}$, and
$W_0$ imposes $\norm B,\norm X\le Y L^{O(1)}$ and
$\norm B\ge Y L^{-O(1)}$. It is a $1$-bounded function
of residues modulo a positive integer $\le L^{O(1)}$ times
the indicator of a bounded number of linear inequalities.
Their normals are integral of height $\le L^{O(1)}$.
Thresholds may be arbitrary and the inequalities strict or weak.
\item The four rational linear forms have height $L^{O(1)}$
or less, distinct directions, and integral values in $I$
on the support. Two signs are positive and two negative.
For \emph{every} positive integer $h$,
\begin{equation}\label{eq:fourpower}
                      \sum_{i=1}^4\epsilon_i\lambda_i^h\ne0 .
\end{equation}
\end{itemize}
We give the squaring argument of \cite[Section~2]{Column}
with moment estimates at the smaller scale $L$, keeping the
primes that will give \eqref{eq:fourpower}.

\subsect{A divisor estimate}
Let $\tau_0(b)$ count divisors of $|b|$ up to $4LE^2$ for
$b\ne0$, and put $\tau_0(0)=0$. For primes $p,\ell\sim L$,
$g\le4LE^2$ and $i=1,2$,
\begin{equation}\label{eq:moment}
       \sum_{s,t\sim Q/g}\tau_0(sp-t\ell)^i\les (Q/g)^2 .
\end{equation}
Open the divisors with least common multiple $v$. Since
$v\le(4LE^2)^i\le Q/g$, the proportion of pairs is
$O((v,p,\ell)/v)$ by counting solutions modulo $v$.
Sum $\tau(v)^i(v,p,\ell)/v$ by an Euler product.
The extra factor at $p$ when $p=\ell$ is $O_i(1)$.
We also use $\sum_{n\le x}\tau(n)^j\ll_j x(\log(2x))^{O_j(1)}$
for fixed $j$, by the same reciprocal sum estimate.

\subsect{Two primes, one retained}
Insert for each $n$ an average on primes $p\sim L$ coprime
to $n$. There are $\gg L/\log L$ such primes uniformly, since
$O(\log Y)$ may be lost. Group by $qp\bmod n$.
The congruence and $(a,q)=1$ imply $(n,q)=1$.
Cauchy's inequality in $n$ and the residue gives
\begin{equation}\label{eq:square1}
 |S(F)|^2\les \frac{N^2}{L^2}
     \sum_n\sum_{b_0\bmod n}
       \abs{\sum_{\substack{q,p\\qp\equiv b_0\bmod n\\(qp,n)=1}}
               \gamma_q\!\!\!\sum_{mn\equiv a\bmod q}F(m)}^2.
\end{equation}
Keep the conventions $q\sim Q$, $(a,q)=1$ and prime $p\sim L$.
In the expansion use $q_1,p,m$ and $q_2,\ell,m_2$.
There are $O(E^2)$ choices of each argument once $n,q_1,q_2$
are given. Inside the double sum the equality $q_1p=q_2\ell$
costs $\les NQL E^4$, since $\ell\mid q_1p$. Otherwise $n$
is counted by $\tau_0(q_1p-q_2\ell)$, by considering the
complementary divisor. The conditions $p=\ell$ or
$(q_1q_2,p\ell)>1$ occupy a proportion $O(1/L)$ of the
$O(Q^2L^2)$ possible tuples, counting primes by integers here.
Their cost is $\les Q^2L^{3/2}E^4$ by Cauchy's inequality
and \eqref{eq:moment}.

Discard these terms and write
\begin{equation}\label{eq:r}
  q_1=gs,\qquad q_2=gt,\qquad (s,t)=1,\qquad
  sp-t\ell=r n,\qquad 0<|r|\le4LE^2/g.
\end{equation}
This uses $(g,n)=1$, so $g\le4LE^2$. We have
$(rn,stp\ell)=1$ by $(sp,t\ell)=1$. By \eqref{eq:moment}
the cost of $g>H$ is $\les Q^2L^2 E^4/H$. Also impose
\begin{equation}\label{eq:regular}
                         |r|\ge L/H,\qquad (r,m)\le H.
\end{equation}
Indeed, for given $g,s,m$ the first congruence gives
$O(E^2)$ choices of $n$. The number of rejected nonzero $r$
is $O(LE^2(1+\tau(m))/H)$ by counting multiples.
Given also $\ell$, reduction of \eqref{eq:r} modulo $\ell$
leaves $O(1)$ choices for $p$, then $t$ is fixed, with
$O(E^2)$ choices of $m_2$. Summing first over $m$ and
using $\sum_{g\le H}Q/g\les Q$ bounds the cost by
$\les QML^2 E^6/H$. For the retained sum $\cW$ in the
expansion of \eqref{eq:square1} we obtain
\begin{equation}\label{eq:firstcost}
           |S(F)|^2/Y^4\les E^{10}/H+
                              E^2|\cW|/(Y^2 L^2).
\end{equation}

Choose $u,v$ by $su-tv=a$, $1\le u\le t$. They are unique.
There are integers $j,k$ with
\begin{equation}\label{eq:jk}
       \ell m=js+rv,\qquad p m_2=kt+ru,\qquad
                             |j|,|k|\ll LgE^2.
\end{equation}
For instance $rvn\equiv-t\ell v\equiv\ell a\bmod s$.
Conversely, for integral arguments the two original
congruences are precisely
\begin{equation}\label{eq:lift}
        g\ell\mid vp-u\ell+jn,\qquad gp\mid vp-u\ell+kn .
\end{equation}
Multiplication of the expressions on the right by $s,t$
respectively gives $\ell(mn-a),p(m_2n-a)$.

Keep $\ell$ in the outer sum with $g,s,t$. Write
$z=(p,r,j,k)$, with the conditions just imposed, so
$n,m,m_2$ are determined. Cauchy's inequality gives
\begin{equation}\label{eq:square2}
   |\cW|^2\ll Q^2 L\cV,\qquad
   \cV=\sum_{g,s,t,\ell}\abs{\sum_z F(m)\ov{F(m_2)}}^2 .
\end{equation}
A prime on a symbol will mark the second copy. At fixed
$g,s,t,\ell$, the number of choices with given $p$ is
$A_p\ll E^4\tau_0(sp-t\ell)$. Thus the number of terms
before squaring, summed also on the outer variables, is
$\les Y^2 L^2E^6$. In the expansion there are
$\les Y^2L^3 E^{10}$ terms, by
$(\sum_p A_p)^2\ll L\sum_p A_p^2$ and \eqref{eq:moment}.
Those with $p=p'$ cost $\les Y^2L^2 E^{10}$.
We remove them.
\subsect{The two columns}
By \eqref{eq:jk} and $(s,\ell)=1$,
\begin{equation}\label{eq:d}
    d=\frac{jr'-j'r}{\ell}=\frac{r'm-rm'}s\in\Z,\qquad
                  |d|\ll L E^4.
\end{equation}
This integrality is the reason to keep the same $\ell$.
Retain
\[
                        |d|>L/H^4,\qquad rk'-r'k\ne0 .
\]
For given outer variables and $z$, a value of $d$ determines
$r'$ modulo $|r|/(m,r)\ge L/H^2$. There are $O(H^2E^2)$
possibilities, each fixing $m'$. There are $O(E^2)$ choices
for $n'$ by $m'n'\equiv a\bmod gs$. This fixes $p'$, leaving
$O(E^2)$ choices of $m'_2$. Thus the small $d$ cost
$\les Y^2L^3E^{12}/H^2$. If $rk'=r'k$, then
$r p'm'_2=r'p m_2$, so $p'\mid p m_2$ as $(p',r')=1$.
At fixed outer variables this costs
\[
       \ll (\log Y)(\sum_p A_p)\max_p A_p
                         \les L^{1/2}\sum_p A_p^2 .
\]
This gives $\les Y^2 L^{5/2} E^{10}$ by \eqref{eq:moment}.
For the remaining sum $\cV_*$,
\begin{equation}\label{eq:Verr}
                      |\cV-\cV_*|\les Y^2L^3E^{12}/H^2 .
\end{equation}

Write $X=(m,m')^t$, $B=(b,b')^t$, where
\[
 \begin{pmatrix}\ell m&b\\\ell m'&b'\end{pmatrix}
    =\begin{pmatrix}j&r\\j'&r'\end{pmatrix}
      \begin{pmatrix}s&t\\v&u\end{pmatrix}.
\]
It follows that
\begin{align}
  &\det(X,B)=ad,\quad sb=t\ell m+ar,\quad
                                    sb'=t\ell m'+ar',\label{eq:col}\\
  &s=\frac{r'm-rm'}d,\qquad v=\frac{-j'm+jm'}d,\qquad
   t=\frac{r'b-rb'}{\ell d},\qquad u=\frac{-j'b+jb'}{\ell d}.
                                                       \label{eq:undo}
\end{align}
In particular $b,b'\asymp LM$. There are
$O(Y^2L^2 E^8 H)$ possible matrices. For fixed $X$, put
$c=(m,m')$. There are $O(LE^4 |a|/c)$ nonzero $d$ with
$c\mid ad$. The complementary column lies on a progression
of step $X/c$ for each such determinant, allowing $O(Lc)$
choices. Sum on $X$ and use $|a|\le H$.

Each matrix fixes $d$. For a label $\pi=(g,\ell,z,z')$
the two other arguments of $F$ are
\begin{align}
 L_{\pi,1}(B)&=\frac{b+(k-j)t}{p}
  =\frac{(kr'-rj')b+r(j-k)b'}{p\ell d},\label{eq:row}\\
 L_{\pi,2}(B)&=\frac{b'+(k'-j')t}{p'}
  =\frac{(k'-j')r'b+(jr'-k'r)b'}{p'\ell d}.\notag
\end{align}
The determinant of the numerator rows is $\ell d(kr'-rk')$.
Say that $\pi$ is admissible at the matrix if the reconstruction
gives a term of $\cV_*$. It is then unique for this matrix and
label. Apply Cauchy's inequality to remove $F(m)\ov{F(m')}$,
obtaining
\begin{align}
   |\cV_*|^2&\ll Y^2 L^2E^8H\cU,\label{eq:square3}\\
   \cU&=\sum_{X,B}
       \abs{\sum_{\pi\ \mathrm{admissible}}
       \ov{F(L_{\pi,1}(B))}F(L_{\pi,2}(B))}^2 .\notag
\end{align}

\subsect{Separating all powers}
Compare labels $\pi,\wt\pi$ in the expanded square. The
distinct primes $\wt p,\wt p'$ have product exceeding $|d|$.
Choose one of them, say $P=\wt p$, with $P\nmid d$.
The row
\[
   P L_{\wt\pi,1}=(1,0)+
             \frac{\wt k-\wt j}{\wt\ell d}(\wt r',-\wt r)
\]
is integral at $P$ and nonzero modulo $P$. On the vector
$(\wt r,\wt r')^t$ its value is $\wt r$, a unit at $P$. The other row of $\wt\pi$ is
integral at $P$. For $P=\wt p'$ interchange the two copies.
If $P\notin\{p,p',\ell\}$, both rows of $\pi$ are integral
at $P$ as well. After multiplication by $P^h$ and reduction
modulo $P$, precisely one summand in the signed sum of
$h$th powers survives, for \emph{each} $h\ge1$. This argument
is in the polynomial ring, irrespective of the values at $B$.

We count the exceptions together with cross-pairs of
proportional directions. Fix a matrix and a first label. In
the next count omit tildes on the second label. If its first
direction is prescribed by a primitive integral row $(A,C)$,
then $p\mid Ab+Cb'\ne0$ or $p\mid b$. Indeed the first
numerator row in \eqref{eq:row} is an integral multiple
of $(A,C)$. If $p$ divides that multiple then $p\mid j-k$
because $(r,p)=1$, giving $p\mid b$. The row $(A,C)$ can be
taken of height $L^{O(1)}$, so there are $O(\log Y)$ possible
primes. For failure of the prime test above, one of the
primes is already prescribed among three choices.

Fix $p$ in this count. We have
\begin{equation}\label{eq:rdiv}
        s(pm-b)=r(mn-a),\qquad r\mid pm-b\ne0.
\end{equation}
There are at most $2\tau(|pm-b|)$ choices of $r$.
Li \cite[Lemma~4.3]{LiFixed} observed in the setting of
\cite{Column} that fixing one direction still leaves
a choice for the second argument. Here we may have
only $p$ prescribed. We count both arguments.

Fix $g\le H$. The congruences $r'm\equiv rm'$ and
$r'b\equiv rb'$ modulo $|d|$ put $r'$ in at most
one class modulo $|d|/(m,b,d)$. By \eqref{eq:col},
$(m,b)\le |a|(m,r)\le H^2$. Since $|d|>L/H^4$ and
$|r'|\le4LE^2/g$ by \eqref{eq:r}, we have
$O(1+H^6E^2/g)=O(H^6E^2/g)$ choices for $r'$.
The prime $\ell$ divides $r'b-rb'\ne0$, and
$r'\mid p'm'-b'$ leaves $O(H^2)$ choices of $p'$
since $|r'|/(m',r')\ge L/H^2$.

Equations \eqref{eq:undo} determine $s,t$ without
knowledge of $j,j'$, and these determine $u,v$.
We now know $n,n',j,j'$ by \eqref{eq:r} and
\eqref{eq:jk}. As $(nn',gt)=1$ and $gt\sim Q$,
the congruences $m_2n\equiv m'_2n'\equiv a\bmod gt$
allow at most $(1+M/(gt))^2\ll E^4$ pairs.
Each pair gives $k,k'$ by \eqref{eq:jk}.
For a given matrix and $p$ we thus have
\begin{equation}\label{eq:fixedp}
    \les \tau(|pm-b|) H^8 E^6 \sum_{g\le H}1/g
          \ll H^9 E^2 \tau(|pm-b|)
\end{equation}
choices, since $E^4\log(2H)\ll H$ for large $C_0$.
The same holds with primes on the variables.

To use \eqref{eq:fixedp} with $\tau(|pm-b|)\le L^{1/100}$,
bound the exceptions in this count only. There are $O(YE)$
choices of $m$, $O(L)$ of $p$, and $|pm-b|\ll YLE$.
For any fixed $j_0$ the number of $b$ with $pm-b\ne0$ and
$\tau(|pm-b|)>L^{1/100}$ is
$\les YLE L^{-j_0/100}$. All possible $d$ and both labels
cost $L^{O(1)}$. At a fixed determinant and $(m,b)$, the step
for completing the second row has length at least
$M/(m,b)\ge M/H^2$. Hence all completions cost only
$L^{O(1)}$ as well. Take $j_0$ an absolute constant large
enough for the total to be $\les Y^2/L$, also for the other
row. No test on the divisor function is imposed on the
terms to be evaluated below.

By the count of one label after \eqref{eq:square2}, the
exceptional pairs in \eqref{eq:square3} now cost at most
\[
                         \les Y^2 L^{3+1/100} E^{12} H^9 .
\]
The remaining terms must have a sum of modulus at least $Y^2$
for $C_0$ large. Otherwise \eqref{eq:square3} and
\eqref{eq:Verr} give
\[
 \frac{\cV}{Y^2 L^3}\les
       E^{12}/H^2+L^{-99/200}E^{10}H^5.
\]
Then \eqref{eq:square2} and \eqref{eq:firstcost} contradict
$|S(F)|\ge Y^2/E$, since $H=L^{1/1000}$ and $E\ge\log Y$.

\subsect{Recovering every condition}
Fix both labels and $d$ in the remaining sum at cost
$L^{O(1)}$. The two tests on directions and denominators
depend only on these choices. Set $D=-ad$. On
$\det(B,X)=D$, the recovery formulas give $su-tv=a$ for
each label. With $(gst,a)=1$ this ensures $(s,t)=1$.
All the quantities in \eqref{eq:undo}, \eqref{eq:row} and
$n=(sp-t\ell)/r$, and their counterparts, are rational
linear forms of height at most $L^{O(1)}$. Their integrality
and \eqref{eq:lift} can be tested by congruences of modulus
at most $L^{O(1)}$. The latter recover the full congruences,
even for $(g,st)>1$, so $(n,gst)=1$ follows.
The coprimalities with $p,p',\ell$, the conditions in
\eqref{eq:regular} and all remaining tests are congruences
at small moduli or linear inequalities, including $1\le u\le t$
and every restriction to $I$. Conversely these conditions
reconstruct exactly the original terms. There are only boundedly
many tests. Clearing denominators and taking a common modulus
gives \eqref{eq:four} with all the asserted properties.

%% file: integral.tex
\section{Integral complements and eight forms on a square}\label{sec:integral}

Write the content of $B$ as $h_0$. It divides $D$, so fix
it at cost $L^{O(1)}$, put $B=h_0v$, $X=w$, and replace
$D$ by $D/h_0$ and each $\lambda_i$ by $h_0\lambda_i$.
The new $v$ is primitive. Enlarge a bound $H=L^{O(1)}\ge L$
to cover $|D|$, all heights, the modulus $m_0$ in $W_0$,
the size restrictions $Y/H\le\norm v\le HY$, $\norm w\le HY$
and the reciprocal of the normalized lower bound. Thus
\begin{equation}\label{eq:prim}
     \abs{\sum_{\substack{\det(v,w)=D\\v\ \mathrm{primitive}}}
        T(v,w)}\ge Y^2/H,\qquad
 T(v,w)=W_0(v,w)\prod_{i=1}^4\cc_i F(\lambda_i(v))
\end{equation}
with the substitutions understood. On a column of length
comparable to $Y$ the completions are spaced by that length.
The paucity of completions is why we change basis before
removing $w$. We use the bounded bases of
\cite[Section~4.1]{Thrubwell} and the correction in
\cite[Section~3]{Column}. A single local condition on the
\emph{image} column will separate both the directions and the
signed sums of powers.

\subsect{Changes preserving the determinant}
Take a mesh parameter $R$ a sufficiently large power of $H$,
and then a prime $P$ between $R^{C}$ and $2R^C$, where $C$
is sufficiently large depending on $J$. The choices below
are in this order, with $Y$ taken larger than any fixed power
of $H,R,P$ required here by increasing $C_J$ in
Proposition~\ref{pr:extract}. Use
\[
  \cG=\{g=A/P\in\SL_2(\Q)\setminus\SL_2(\Z):
          A\in M_2(\Z),\quad\max(\norm g,\norm{g^{-1}})\le K_0\}
\]
with Euclidean operator norms and a large absolute constant
$K_0$. This set is closed under inversion. At $v\ne0\bmod P$
call $g$ admissible if $v'=gv$ is integral and nonzero
modulo $P$. The number of choices $d(v)$ depends only on
$v\bmod P^2$. For primitive $v$, admissibility makes $v'$
primitive since $Pg^{-1}$ is integral.

We have uniformly
\begin{equation}\label{eq:deg}
                                  d(v)\asymp P.
\end{equation}
In fact, $\Lambda_g=g^{-1}\Z^2$ has covolume one and contains
$\Gamma_v=\Z v+P\Z^2$, which has covolume $P$. Such
overlattices correspond to the $P+1$ lines of the plane
$P^{-1}\Gamma_v/\Gamma_v$. Omit $\Z^2$ and the lattice
containing $v/P$. For any other line, an oriented basis of
the lattice gives $g^{-1}$ with $Pg^{-1}$ integral, and hence
$Pg$ integral, subject only to the norm bounds. Each lattice
has $O_{K_0}(1)$ allowed bases by the bound on integral
transition matrices.

For $0<\rho<1/3$, a nonzero vector of length below $\rho$
would be $b/P$ with $b\in\Gamma_v$, $0<\norm b<\rho P$.
It determines the line. There are $O(\rho P+1)$ possible
$b$, since modulo $P$ a suitable coordinate determines
the other. Every remaining lattice has a bounded basis in
terms of $\rho$ alone. Take a shortest vector, bounded in
length by Minkowski's theorem, and reduce a complement
along it. This proves \eqref{eq:deg} on first choosing $\rho$
small and then $K_0$ large.

For $\det(v,w)=D$ set
\begin{equation}\label{eq:shear}
                v'=gv,\qquad w'=gw+(z/P)v',
                 \qquad 0\le z<P,\quad z\in\Z .
\end{equation}
There is a unique $z$ making $w'$ integral. Indeed
$\det(v',Aw)=PD$ and $v'\ne0\bmod P$, so $Aw+zv'=0\bmod P$
has a unique solution. It only uses $v\bmod P^2$ for given
$D,g$, since changing $w$ to any solution of the determinant
equation modulo $P$ adds a multiple of $v\bmod P$ and
$Av=0\bmod P$. This defines the rule locally as well.
The inverse uses $g^{-1}$ and a minus sign on the shear.
Uniqueness in the inverse direction gives back the same
integer $z$ in the indicated range. The determinant is
preserved, and we have a bijection on integer completions.
Thus the sum inside \eqref{eq:prim} equals
\begin{equation}\label{eq:return}
   \sum_{\substack{\det(v,w)=D\\v\ \mathrm{primitive}}}
     \ \sum_{g\ \mathrm{admissible\ at}\ v}
                                 \frac{T(v',w')}{d(v')}.
\end{equation}
The normalization is at the image. All contributing preimages
have $\norm v,\norm w\ll HY$, $\norm v\gg Y/H$, with
$O(H^2)$ possible $w$ per primitive $v$.

\subsect{Polynomials at the image}
Clear the denominators of the four rows $\lambda_i$ and of
each nonzero polynomial
\[
              T_j=\sum_i\epsilon_i\lambda_i^j,\qquad 1\le j\le J.
\]
Use the same notation $T_j$ after clearing denominators.
All these integral polynomials are nonzero modulo $P$ by the
choice of $P>H^{C'(J)}$ with $C'(J)$ large. Before changing
variables, remove images $v'$ where any of these polynomials
vanishes modulo $P$. There are $O_J(1)$ forbidden projective
points. Counting by one coordinate and using $P<Y$ and the
bound for the number of completions, this costs
$O_J(H^{O(1)}Y^2/P)$. By \eqref{eq:return} this is the cost
in the transformed sum too. The new test is local on
$v\bmod P^2$.

Consider two admissible bases $g=A/P,\ g'=A'/P$ for the
same $v$, with $\Lambda_g\ne\Lambda_{g'}$. Assume both images
pass the test, with only the local conditions on $v$.
Write
\begin{equation}\label{eq:C}
     g'g^{-1}=C/P,\qquad C=A'\ad(A)/P.
\end{equation}
The matrices $A,A'$ have rank one modulo $P$ with common
kernel the line of $v$, so $C$ is integral. It is nonzero
modulo $P$ since otherwise $g'g^{-1}\in\SL_2(\Z)$ and the
lattices are equal. We have $\det C=P^2$ and
\[
              C(gv)=P(g'v),\qquad \ad(C)(g'v)=P(gv).
\]
Reducing these identities and using rank one gives
\begin{equation}\label{eq:image}
       \ker(C\bmod P)=\langle gv\rangle,\qquad
       \operatorname{im}(C\bmod P)=\langle g'v\rangle .
\end{equation}
Indeed the image of $C$ modulo $P$ is the kernel of its
adjugate.

It follows that the eight rows $\lambda_i g,\lambda_i g'$
have different directions. Otherwise, using primitive integer
representatives $l,l'$ for the two original rows, we would
have $l'C=b_0 l$ for some integer $b_0$. By \eqref{eq:image}
and the exclusion on $g'v$, $l'C$ is nonzero modulo $P$.
Hence $P\nmid b_0$ and $l$ annihilates $gv\bmod P$,
also excluded. Moreover, if $T_j\circ g=T_j\circ g'$, then
\[
                         T_j(Cx)=P^j T_j(x)
\]
identically. Reduction modulo $P$ forces $T_j$ to vanish on
the line of $g'v$, again impossible. This proves precisely
the nonvanishing needed for the signs in the product of
one copy and the conjugate of the other.
\subsect{Rounding the complement}
Record $w\bmod m_0$ and round the two coordinates of $w$ to
mesh $Y/R$. These data $\beta$ have $O((HR)^{O(1)})$ possible
values. In \eqref{eq:return} keep all periodic tests exact,
since $P$ is invertible modulo $m_0$. Use the rounded values
only in real inequalities. A change of an inequality requires
the image to have an integral linear form with coefficients
bounded by $H$ within $O(HY/R)$ of its threshold. We show
that the total cost is
\begin{equation}\label{eq:boundary}
                           \les H^{O(1)}Y^2/\sqrt R ,
\end{equation}
independently of $P$. The unit total preimage weight is
important here.

Permuting rows and columns, write a nonconstant form as
$b x+c y+d u+e v_2=s$ on a matrix with rows $(x,y),(u,v_2)$,
with $b\ne0$. At fixed $v_2,s$ we have
\[
           (by+d v_2)(bu+c v_2)
               =\big(bs-(be-cd)v_2\big)v_2\ \pm b^2D .
\]
The factors determine the other entries uniquely. Write
$m=(bs-c_0v_2)v_2+c_1$ for the right side, with
$c_0=be-cd$, $c_1=\pm b^2D\ne0$. For $m=0$ we have
$v_2\mid c_1$, then $s$ fixed and $O(H^{O(1)}Y)$ choices of
the two factors. When $m=c_1$ either $v_2=0$ or $bs=c_0v_2$,
so there are $O(H^{O(1)}Y)$ pairs $(s,v_2)$, each with
at most $2\tau(|c_1|)$ factorizations.

Otherwise each $(s,v_2)$ costs at most $2\tau(|m|)$.
There are $O(H^{O(1)}Y^2/R)$ pairs in the band.
For fixed $m$ there are at most $2\tau(|m-c_1|)$ pairs,
by first choosing $v_2\mid m-c_1$. Thus
\[
 \sum_{s,v_2}\tau(|m|)^2
    \ll \sum_{\substack{|m|\le H^{O(1)}Y^2\\m\ne0,c_1}}
           \tau(|m|)^2\tau(|m-c_1|)\les H^{O(1)}Y^2
\]
by Cauchy's inequality and fixed divisor moments, with the
exceptional values excluded on both sides. A second use of
Cauchy's inequality on the band gives \eqref{eq:boundary}.
We can now choose $R$ and then $P$ so
that the absolute value after the omissions and rounding
is at least $Y^2/(2H)$.

\subsect{Cauchy's inequality on the first column}
For each primitive $v$, bound the sum on $w$ by $O(H^2)$
times the maximum of the absolute inner sum over $\beta$.
After squaring by Cauchy's inequality extend by positivity
from primitive $v$ to the full box. It follows that
\begin{equation}\label{eq:cs4}
     \frac{Y^2}{H^{O(1)}}\ll
     \sum_\beta\sum_{\norm v_\infty\ll HY}
       \abs{\sum_g c_{\beta,g}(v)
         \prod_{i=1}^4\cc_i F(\lambda_i(gv))}^2 .
\end{equation}
Use zero at $v=0\bmod P$, and the local definitions of
admissibility, $z$ and the polynomial tests elsewhere.
There are $O(P)$ active choices per column with coefficients
$O(1/P)$ by \eqref{eq:deg}. For fixed $\beta,g$ the
coefficient is constant on each class modulo $m_0P^3$ subject
to boundedly many linear inequalities, since $v\bmod P^3$
determines $gv\bmod P^2$. The new normals have height
$(PH)^{O(1)}$ after clearing denominators.

In the expanded square two bases defining the same lattice
cost $O((HR)^{O(1)}Y^2/P)$ in total, by the bounded number
of bases per lattice. Choose $C$ in the definition of $P$
large enough that at least half the lower bound remains.
All other pairs meet \eqref{eq:image} and give eight forms
with \eqref{eq:powers}. Fix $\beta,g,g'$ and the residue of
$v$. There are at most $L^{O_J(1)}$ choices by the entry
bounds on $A,A'$. Include any remaining integrality and
interval tests on the arguments in the residue and inequalities,
splitting into further classes at the same type of cost.

We are left with eight homogeneous forms on a single class
of the plane of modulus $u\le L^{O_J(1)}$, in a polygon
inside a box of radius $O(HY)$ with boundedly many sides.
For some such choice the sum of the product has modulus
at least $Y^2L^{-O_J(1)}$. Tile the plane by half-open
squares of side $uT$ with
$T=\lfloor Y/(u L^{C_2})\rfloor$. For $C_2$ large depending
only on the previous exponents, the squares meeting the
boundary contain in total $O(HY(1+uT))$ integer points,
costing less than half the lower bound. Increase $C_J$ if
needed to have $T\ge Y/(2u L^{C_2})$. There are at most
$L^{O_J(1)}$ interior squares. One gives \eqref{eq:8forms}
after writing its points in the residue class as $u z+b$
for $z\in[T]^2$. This gives the \emph{same} shift $b$ for
all eight forms, completing Proposition~\ref{pr:extract}.

%% file: descent.tex
\section{Lowering the class of a single nilsequence}\label{sec:descent}

Proposition~\ref{pr:lower} is a statement about one sequence
on several forms. The large average is on a product group.
The factorization we need is on the original group, on an
interval which can be much longer than any arithmetic
progression in the average.

\subsect{Conventions and quantitative bounds}
Use the conventions of \cite[Section~2]{Leng}. The group $G$
is a connected simply connected nilpotent Lie group, $\Gamma$
a discrete cocompact subgroup. Put $\lie=\log G$. A filtration
of degree at most $k$ has
\[
  G=G_0=G_1\supseteq\cdots\supseteq G_{k+1}=\{1\},\qquad
  [G_i,G_j]\subseteq G_{i+j},
\]
with connected rational subgroups. We distinguish it from
$G_{(1)}=G$, $G_{(j+1)}=[G,G_{(j)}]$. In particular
$G_{(s)}\subseteq G_s$ is central and $s\le k$.
Use an adapted Mal'cev basis $X_1,\ldots,X_d$ with rational
structure constants of height at most $D$, the subalgebras
$\lie_j=\log G_j$ spanned by terminal segments and
$\Gamma$ given by integral coordinates in
$\exp(x_1X_1)\cdots\exp(x_dX_d)$. We use the associated
right-invariant path metric and quotient metric, and the sum
of the Lipschitz seminorm and supremum norm. The vertical
frequency $\zeta$ is a real homomorphism on $G_{(s)}$
integral on its lattice, with size measured by the Lipschitz
constant of $e\circ\zeta$ on the central torus. Horizontal
characters are homomorphisms to $\R$ integral on $\Gamma$.
They are integral linear forms in the Mal'cev coordinates
and annihilate the derived algebra. We use a character also
for its differential.

A one-variable polynomial sequence can be written as an
ordered product of terms $g_j^{\binom nj}$ with $g_j\in G_j$,
including $j=0$. Equivalently $\log g(n)$ is a polynomial
with its coefficient of $n^j$ in $\lie_j$. Indeed one direction
follows by the Campbell--Hausdorff formula. For the other,
resolve the coordinates on successive complements of
$\lie_{j+1}$ in $\lie_j$, starting at $j=1$ after removing
the constant. Each layer has degree at most $j$ and its
binomial expansion can be lifted by products of the required
type. Products and inverses preserve polynomiality. The same
argument uses total degree in several variables.

Throughout this proof a bound $K_1$ may increase a bounded
number of times, always of the form
$D^{O_k((1+d)^{O_k(1)})}$. For example, taking bases for the
kernels, sums or intersections of rational subspaces specified
by at most $(1+d)^{O_k(1)}$ rows of height at most $K_1$
costs at most a new $K_1$. Clear denominators, take minors
and use Cramer's rule. In Mal'cev and exponential coordinates
the conversion and group operations have degree $O_k(1)$
and coefficient heights at most $K_1$
\cite[Lemmas~B.1 and B.2]{Leng}. Rational subgroups have
adapted bases for the induced filtration with this same
type of control \cite[Lemma~B.12]{Leng}. These facts also
show that $G_{(s)}$ has rationality at most $K_1$, using
the brackets of $s$ basis elements. The vertical expansion
used in Section~\ref{sec:transfer} therefore has the stated
bounds. The number of frequencies there is bounded by counting
integer vectors of length at most $K_1$ in dimension at most $d$.

\subsect{The product group}
We may assume $g(0)=1$. Write $g(0)=x\gamma$ with $x$ in
a bounded fundamental domain and $\gamma\in\Gamma$. Replace
$g(n)$ by $x^{-1}g(n)\gamma^{-1}$ and $\Phi$ by its left
translate by $x$. This preserves the vertical frequency by
centrality and costs at most $K_1$ for the Lipschitz norm,
as in \cite[Lemma~2.1]{Leng}. If $\zeta=0$ we can descend
immediately to the quotient by $G_{(s)}$ using
\cite[Lemma~3.10]{LSS}. Assume $\zeta\ne0$.

Apply \cite[Theorem~4]{Leng} to the product nilsequence in
\eqref{eq:crit}, with the product filtration. The affine
arguments take integer values on $\Z^t$ by first differences
since $T\ge2$. The product sequence is polynomial and the
tensor product of the functions has nonzero vertical
frequency $(\epsilon_i\zeta)_i$. Ordering the bases by
filtration layer gives a product basis, and the complexity,
Lipschitz norm and frequency size are at most $K_1$
(see also \cite[Section~3]{LSS}). Take the parameter for
the lower bound on the average smaller than both $1/10$
and $1/D$. The short-side alternative of that theorem is
excluded by $T\ge Y/D$ and the hypothesis on $Y$.

In detail, we obtain a list of $O(d)$ horizontal characters
$\eta=(\eta_i)_i$ of the product of height at most $K_1$.
For each, the polynomial
\begin{equation}\label{eq:eta}
               \sum_i\eta_i\big(g(\nu_i(u z+b))\big)
\end{equation}
has $C^\infty[T]^t$ norm at most $K_1$. This means that each
nonconstant coefficient in the multivariate binomial basis of
index $\alpha$ has distance at most $K_1/T^{|\alpha|}$
from an integer. In the common real kernel of these characters
all left-normed brackets of length $s$ are annihilated by
$(\epsilon_i\zeta)_i$. This last assertion is equivalently
a statement about Lie brackets. At length $s$ the group
commutator has logarithm the Lie bracket, and brackets
depend only on the images in the horizontal quotient
$\hor=\lie/[\lie,\lie]$. At $s=1$ the bracket is the identity.

\subsect{Recovering each homogeneous degree}
Write
\[
          \log g(n)=\sum_{j=1}^k n^j X^{(j)},\qquad
    X^{(j)}\in\lie_j,\qquad v_j=X^{(j)}\bmod [\lie,\lie].
\]
Change the polynomial \eqref{eq:eta} to monomials, multiplying
by a bounded common denominator depending only on $k,t$.
Then substitute $z=(x-b)/u$ and multiply by $u^k$.
Each coefficient of degree $j\ge1$ is now within $K_1/Y^j$
of an integer. Indeed the polynomial with the rounded
coefficients has integral nonconstant coefficients after these
operations. An error at degree $l\ge j$ contributes at most
\[
                O_k\big(u^k(1+\norm b)^{l-j}K_1/T^l\big)
                                  \le K_1'/Y^j
\]
with another allowed bound $K_1'$. The constant term cannot
contribute. This is where the common affine substitution is used.

Consequently there is an integer $A\le K_1$ such that
for every $\eta$ on the list, $1\le j\le k$ and $|\alpha|=j$,
\begin{equation}\label{eq:constraints}
 \norm{ A\sum_i [x^\alpha]\nu_i(x)^j\,\eta_i(v_j)}
                        _{\R/\Z}\le K_1/Y^j .
\end{equation}
Increase $A$ by a common denominator of the rational
coefficients of the powers, adjusting $K_1$. Denote by
$L_j$ the matrix of the displayed linear functionals on
$\hor$, including $A$. Its pullback to $\lie$ has integral
coordinates of size at most $K_1$. Put
\[
                 V_j=\ker_{\R} L_j,\qquad
                 V=V_1+\cdots+V_k .
\]
For $w_l\in V_{j_l}$, the tuple
$(\nu_i(x)^{j_l}w_l)_i$ belongs to the common horizontal
kernel on the product, for every real $x$. Use the bracket
conclusion on $s$ such tuples. Multilinearity gives
\begin{equation}\label{eq:bracket}
 \left(\sum_i\epsilon_i\nu_i(x)^{j_1+\cdots+j_s}\right)
                 \zeta([w_1,\ldots,w_s])=0
\end{equation}
as a polynomial identity, with arbitrary lifts of the $w_l$.
The first factor is nonzero by \eqref{eq:crit}. Thus $\zeta$
vanishes on all brackets of length $s$ from $V$, by
multilinearity again. This explains the upper degree $ks$.
If $H$ is the preimage of $V$ in $G$, it is a connected
rational normal subgroup containing $[G,G]$, and
\begin{equation}\label{eq:kill}
                              \zeta(H_{(s)})=0.
\end{equation}
\subsect{Splitting the original sequence}
We give the coefficient calculation to ensure that the
factorization respects the filtration even when the image
of $\lie_j$ in $\hor$ is proper. Let $A_j$ be the restriction
to $\lie_j$ of the pullback of $L_j$. By \eqref{eq:constraints}
there is an integer vector $m_j$ within $K_1/Y^j$, in maximum
norm, of $A_jX^{(j)}$. In fact $m_j$ belongs to the real image
of $A_j$. A basis for the annihilator of that image consists
of integral rows of height at most $K_1$ after clearing
denominators. The value of each on $m_j$ is an integer of
absolute value less than one by the hypothesis on $Y$.

Take a rational right inverse on the image, using a full
rank minor of $A_j$, with the zero map in rank zero.
Apply it to $m_j$ and $A_jX^{(j)}-m_j$ respectively to get
$Z_j,E_j\in\lie_j$ with
\[
  X^{(j)}-Z_j-E_j\in\ker A_j,\qquad
       \norm{E_j}\le K_1/Y^j,\qquad
       b_0 Z_j\in\Z^d\quad (1\le b_0\le K_1).
\]
Here we use the coordinates in the original basis and take
one denominator for all $j$. No bound on the numerators
of $Z_j$ is needed. Define
\[
 \gamma(n)=\exp\left(\sum_j n^j Z_j\right),\qquad
 \varepsilon(n)=\exp\left(\sum_j n^j E_j\right),\qquad
 h(n)=\varepsilon(n)^{-1}g(n)\gamma(n)^{-1}.
\]
All three sequences are polynomial for the given filtration.
In the horizontal quotient the projection of $h(n)$ lies in
$V$, so $h$ takes values in $H$. Its logarithm has polynomial
coefficients in $\log H$ by interpolation. Thus it is
polynomial for the induced filtration on $H$.

The coordinates of $\gamma(n)$ have a common denominator
at most $K_1$ for every integer $n$. This follows also for
Mal'cev coordinates by the rational polynomial conversion.
The orbit $\gamma(n)\Gamma$ has period at most $K_1$
by \cite[Lemmas~B.13 and B.14]{Leng}. Directly, the
Mal'cev coordinates of $\gamma(n)^{-1}\gamma(n+p)$ are
polynomials in $n,p$ with a bounded common denominator
and zero constant term in $p$, so taking $p$ a multiple
of the denominator suffices. On $[\lceil DY\rceil]$ the
coordinates of $\varepsilon(n)$ are bounded by $K_1$ and
successive distances are at most $K_1/Y$ by the polynomial
group law and the bounds on $E_j$.

\subsect{Removing a central subgroup}
Partition this interval into at most $K_1$ intervals so
that on each one $\varepsilon(n)$ is within
$1/(D(1+\norm{\Phi}_{\Lip}))$ of a constant $\varepsilon_0$.
Right invariance bounds the resulting error in $f(n)$ by
$1/D$ independently of $h(n)\gamma(n)$. On a class of the
period of $\gamma(n)\Gamma$ write its value as
$\gamma_0\Gamma$ with $\gamma_0$ in a bounded fundamental
domain. It suffices on this piece to use
\[
        \Phi\big(\varepsilon_0\gamma_0
                       (\gamma_0^{-1}h(n)\gamma_0)\Gamma\big).
\]
The conjugated sequence is polynomial in $H$ since $H$ and
the groups $G_j$ are normal in $G$. On $H/(H\cap\Gamma)$
the translated function is invariant under $H_{(s)}$ by
\eqref{eq:kill} and centrality in $G$. Its Lipschitz norm
is at most $K_1$, using the adapted basis above. Indeed
translation by an element of bounded coordinates and the
inclusion of $H$ distort small increments by at most $K_1$
by the coordinate laws, or \cite[Lemmas~B.3--B.5]{Leng}.
By right invariance one can check this on increments at
the identity before passing to the quotient metrics.

The rationality of $H_{(s)}$ in $H$ is bounded by $K_1$
using brackets of basis elements. By \cite[Lemma~3.10]{LSS}
we may pass to the quotient of $H$ by $H_{(s)}$ with the
image lattice and filtration. The induced complexity and
Lipschitz norm are at most a new $K_1$. This decreases the
class to at most $s-1$, giving a constant for $s=1$.
Summing the restrictions to the disjoint pieces proves
Proposition~\ref{pr:lower}.

%% file: characters.tex
\section{Short periods, large coefficients and the maximum}\label{sec:characters}

\subsect{Proof of Proposition~\ref{pr:terminal}}
This is the rational phase calculation of
\cite[Section~7]{Column}. We include it to check the conductor
threshold and the support of the two weights. Reduce $h/d$
to lowest terms, allowing $d=1$, and intersect $I$ with
$(M,2M]$. For fixed $n,q$ we may assume $(n,q)=1$, as
otherwise both terms vanish. Over a common period the means
in $m$ of $e_d(hm)$ times either the indicator or its projection
are both
\begin{equation}\label{eq:zero}
                  \frac1q\ind_{d\mid q}e_d(ha\ov n).
\end{equation}
Use the rightmost phase only when $d\mid q$. Otherwise the
lifts of each class modulo $q$ cancel. For $d\mid q$, the
additive phase on the units modulo $q$ expands in characters
induced from $d$. These all have conductor at most $W$, so
the equality follows from orthogonality.

The projection sum on $I$ equals its length in integers times
\eqref{eq:zero} up to $O(W^3\tau(q)^2/\ph(q))$ for each
$n,q$. There are at most $W\tau(q)$ characters. For each,
expand coprimality to $q$ by M\"obius inversion. The twist
on multiples of any divisor has period at most $W^2$ in
the new variable, giving the asserted error by complete
periods. Summed on $n,q$ this is $O(Y^{1.01})$.

For the indicator write $q=zq'$ with $z$ the full part of
$q$ supported on the primes dividing $d$. There are
$O(QY^{-0.0009})$ moduli with $z>Y^{0.001}$. Indeed
$\sum_z z^{-1/20}=\prod_{p\mid d}(1-p^{-1/20})^{-1}=Y^{o(1)}$
over all such $z$, uniformly by bounding the factors for large
$p$ by arbitrarily small fixed powers of $p$. Use
$z^{-1}\le Y^{-0.00095}z^{-1/20}$ in the tail. The indicator
and mean together cost $O(N(1+M/Q))$ per such modulus.

At the other moduli, open the congruence by additive
orthogonality. After removing the mean the sum at $n,q$ is
\[
   \sum_{\substack{j\bmod q\\l=dj-hq\ne0}}
          e_q(aj\ov n)\ \frac1q\sum_{m\in I}e(-lm/(dq)),
                 \qquad -dq/2<l\le dq/2
\]
using these lifts of $j$. The second factor has modulus
$O(d/|l|)$. Fix $z,l$ and a reduced class of $n\bmod z$.
The part of the phase modulo $z$ depends only on $q$,
as do all conditions on $j=(l+hq)/d$. The remaining phase
is $e_{q'}(a l\,\ov{zdn})$ since $(q',zd)=1$.

Use \cite[Theorem~1]{BC} with lengths comparable to
$zdN,Q/z$, extra variable supported at one, and parameter
$\vartheta=al$. The first sequence is supported on multiples of
$zd$, and the second incorporates the weight above after
division by $d/|l|$. The lengths are $O(Y^{1.003})$ and
their product dominates $|al|$. The product of the two
$\ell^2$ norms is $O(Y^{1+10^{-6}})$ since the first sequence
has $O(N)$ possible nonzero entries. The resulting bound is
\[
  \ll Y^{1+10^{-6}+o(1)}
       \big(Y^{1.003(7/10+1/4)}+Y^{1.003(3/4+1/8)}\big).
\]
Pay $O(Y^{0.002})$ for $z$ and the class, and $O(d\log Y)$
for summing $d/|l|$. Adding the discarded moduli and the
projection error gives $O(Y^{2-1/2000})$ before division by
$Y^2$. This proves Proposition~\ref{pr:terminal}, hence
\eqref{eq:basic}.

\subsect{A short list of classes}
Choose $c>0$ with $c C(1)<1/2$ in \eqref{eq:E0} and
$c<1/2$. We first estimate the first sum of \eqref{eq:L2}
for $1$-bounded $f,g$ with no interval restrictions beyond
their dyads. We can obtain $O_A(MN B^{-A})$ for any fixed
$A\ge1$. In fact, for
$q\le Y/B^{A+10}$ only characters of conductor greater than
$W$ occur in the difference by orthogonality. On each pair
of dyads of moduli and conductors use \eqref{eq:ls}, which
allows \emph{all} classes. Its bound is
\begin{equation}\label{eq:expanded}
             \ll MN/D+\sqrt{MN}D+M\sqrt N+N\sqrt M .
\end{equation}
Since $W/2\le D\le Y/B^{A+10}$, the sum is admissible.

Above this range, pay $O(B^2)$ for the pairs $a,d$ in
$\cR_q(B)$. For each pair, set $n'=dn$ with the weight
supported on multiples of $d$. Both the indicator and the
projection for $mn$ in class $a\ov d$ become those for $mn'$
in class $a$ when $(ad,q)=1$. On each dyad apply
\eqref{eq:basic} with $A_0=1$, $E_0=B^{A+20}$, realizing
absolute values by $\gamma_q$ and setting it to zero on any
unneeded moduli. The scales $M,dN,Q$ are in the permitted
range. The choice of $c$ ensures \eqref{eq:E0} for all
sufficiently large $Y$ in terms of $A$. The bound
$Y^2/E_0$ covers all the costs.

\subsect{From bounded to square summable weights}
By homogeneity take $\norm f_2=\sqrt M,\ \norm g_2=\sqrt N$,
omitting zero sequences. Set
\[
                     D_1=B^{A+10},\qquad T=D_1^{10}.
\]
It suffices to bound the part where $|f(m)|>T$ and the
analogous part on $n$. The part bounded by $T$ in both
variables follows by using the preceding estimate with a
larger exponent. For fixed $a,d$, the number of moduli
contributing to the indicator at $m,n$ is at most
$s(m,n)=\tau(|dmn-a|)$. The argument of $\tau$ is nonzero
for large $Y$. We have
\[
       \sum_{m,n}s(m,n)^4
        \le \sum_{M N<k\le4M N}\tau(k)\tau(|dk-a|)^4
        \les B MN
\]
by Cauchy's inequality and fixed divisor moments up to
$5BMN$. At most $M/T^2$ indices have $|f(m)|>T$. Two
applications of Cauchy's inequality thus bound the indicator
part on this set, including all $O(B^2)$ pairs $a,d$, by
\[
        \les B^2\norm f_2\norm g_2
                        (MN/T^2)^{1/4}(BMN)^{1/4}
        \ll_A MN B^{-A}.
\]
For the projection use \eqref{eq:ls} above $D_1$ up to $W$.
Below $D_1$ pay for $O(D_1^2)$ primitive characters, use
$\sum_{q\le YB}1/\ph(q)\ll\log Y$ and
$\sum_{|f|>T}|f|\le M/T$. Both bounds allow arbitrary
classes. This proves the first moment without the extra cuts.
\subsect{Moving the intervals inside the maximum}
The monomials $m^i n^j$ for a fixed pair of exponents are
positive rationals of polynomial height in $Y$. Their distinct
logarithms therefore have spacing at least $Y^{-C_1}$ for
some fixed $C_1$. With $U=\lceil Y^{C_1+2}\rceil$, replace
the logarithm by
\[
                  \lfloor Ui\log m\rfloor+\lfloor Uj\log n\rfloor.
\]
Every strict comparison between different values is preserved.
An interval on the original monomial therefore has an exact
description by an interval of these integers, keeping or discarding
all representatives of a tied value together. Take an integer
period of polynomial size containing the entire range in centred
representatives. All such interval indicators have Fourier
coefficients bounded by the same $O(1/(1+|l|))$ for centred
frequencies $l$. The phases separate into factors on $m,n$
of modulus one. Multiplying the expansions for $\mathcal E$,
we can take the common majorants outside the sum on $q$ and
the maximum, while for each tuple of frequencies the new
coefficients are fixed across all moduli. The logarithmic
cost is absorbed by increasing $A$ in the preceding proof.

\subsect{The second moment}
For one modulus and one class, on the units modulo $q$ the
unprojected matrix is the permutation $x\mapsto b\ov x$.
The matrix of the difference has operator norm at most one.
Indeed it is the permutation composed with the orthogonal
projection onto the span of the characters of conductor
greater than $W$, by the expansion of the indicator.
Folding $f,g$ onto residue classes increases the norms by
at most $(1+M/q)^{1/2},(1+N/q)^{1/2}$ respectively.
The interval expansion therefore gives
\[
                  qD_q\les\sqrt{(q+M)(q+N)}\sqrt{MN}
                                 \ll_{\mathcal E} B^3 MN
\]
where the logarithmic cost is absorbed in the last bound.
Multiply by $D_q$ and sum, using the first moment with
exponent $2A+4$. This proves Theorem~\ref{th:main}.

\subsect{Removing nonprincipal characters}
For Corollary~\ref{cor:sw} denote by $Z_q$ the maximum as
in \eqref{eq:Dq} of the contribution with
$1<\cond\chi\le W$. We first show
$\sum Z_q\ll_A MN(\log Y)^{-A}$ for each $A$. All constants
here may also depend on $\mathcal E$ and the constants in
\eqref{eq:sw}. Above $D_2=(\log Y)^{C_2}$ with $C_2$
sufficiently large depending on $A,\mathcal E$, use the
interval expansion and \eqref{eq:ls} on dyads. The bound
\eqref{eq:expanded} suffices since $D\le W$.

For smaller conductors suppose \eqref{eq:sw} holds on $m$.
Keep $n$ fixed, so the cuts restrict $m$ to an interval
or to the empty set. Expand coprimality to $q$ by M\"obius
inversion with divisor $l\mid q$. For $l>H_2=(\log Y)^{C_3}$
we have $\sum_{m\sim M,\ l\mid m}|f(m)|\ll M/\sqrt l$
by Cauchy's inequality. Thus the tail costs at most
\[
          \ll M N D_2^2\log Y
                      \sum_{l>H_2}\frac1{\sqrt l\,\ph(l)}
               \ll M N D_2^2(\log Y) H_2^{-1/4}.
\]
Take $C_3$ sufficiently large. For the other divisors use
\eqref{eq:sw} with $C\ge\max(C_2,C_3)$, paying at most
$O(D_2^2 H_2\log Y)$ for characters, divisors and the sum of
$1/\ph(q)$. The exponent $L$ in that estimate is arbitrary.
The other case interchanges $m,n$.

To keep the logarithmic saving in the second moment we
avoid the factor $B^3$. For fixed $d\mid q$ with $d\le W$
we have
\[
 \sum_{\chi\bmod d}^{*}
        \abs{\sum_{m\sim M,\ (m,q)=1} f(m)\chi(m)}^2
             \ll M^2 ,
\]
where the star restricts to primitive characters. Enlarge
to all characters and use orthogonality and $d\le M$.
Cauchy's inequality and the interval expansion give
$Z_q\les MN\tau(q)/\ph(q)$. Consequently
\[
  \sum_{q\le YB}q Z_q^2\le
         \left(\sum Z_q\right)^{1/2}
         \left(\sum q^2 Z_q^3\right)^{1/2},\qquad
             \sum q^2 Z_q^3\les (MN)^3
\]
by divisor moments. This gives Corollary~\ref{cor:sw}.

%% file: inverse.tex
\section{Three specified entries of a matrix}\label{sec:inverse}

We work with $mn-qr=a$, $a$ a fixed nonzero integer, and
$1\le m,n,q,r\le Y$. Each specified entry can be put in any
position by permuting rows and columns or transposing,
allowing for the change of sign of $a$.

\subsect{The box and its boundary}
If any one entry belongs to an interval of length $\eta Y$
with $1/Y\le\eta\le1$, the number of matrices is
\begin{equation}\label{eq:edge}
                              \ll_a \eta\log(2/\eta)Y^2 .
\end{equation}
Take the entry to be $m$ and write $m=t u,q=t v$ with
$(u,v)=1$ and $t\mid a$. There are at most
$1+Y/\max(u,v)$ choices of the other entries at $u,v,t$
fixed, by the step of their progression. To bound the sum
place the interval of $u$ at the beginning and sum on $v$.
This gives \eqref{eq:edge} on summing over $t$.

For normalization the total count is
\begin{equation}\label{eq:total}
     \frac{2Y^2}{\zeta(2)}\sum_{t\mid |a|}\frac1t
                                 +O_a(Y\log(2Y)).
\end{equation}
This also follows from Dhanda, Haynes and Prasala
\cite[Theorem~1 and Section~2]{DHP}. For fixed $a$, their
box of both signs has eight times this main term. There are
eight sign choices in which the products have the same sign,
and interchanging the products changes $a$ to $-a$. Nonzero
products of opposite signs are bounded in modulus by $|a|$,
and a zero entry costs $O_a(Y)$.

Here is a direct count in the positive box. For $v<u$ set
$a_0=a/t$. Count $r\in[Y]$ with
$vr\equiv-a_0\bmod u$. The condition $1\le n\le Y$
costs $O_a(Y)$ in total, since $vr+a_0\le uY$ for
$Y>|a|$ and $vr\le |a|$ allows only boundedly many
pairs. For each $u>1$ the $v$ run over the units, so $r$
must have $(r,u)=(a_0,u)=l$, and each such $r$ occurs
$\ph(u)/\ph(u/l)\le l$ times. This gives
$Y\ph(u)/u+O_a(\tau(u))$ for each $u$.
Sum up to $Y/t$ using
$\sum_{u\le x}\ph(u)/u=x/\zeta(2)+O(\log(2x))$.
The other triangle gives the same main term, and $u=v=1$
costs $O_a(Y)$.

\subsect{Proof of Theorem~\ref{th:inverse}}
Take $c_1=c/2$. In this proof $K$ denotes a quantity bounded
by $\delta^{-O_a(1)}$, allowed to increase a fixed number of
times. In particular every such bound used here is $o(B)$
uniformly in $\delta$ as $Y$ tends to infinity. We work
without the normalizing factor $Y^{-2}$.

Choose $\eta=\delta^{C_0}$ for $C_0$ sufficiently large in
terms of $a$. By \eqref{eq:edge} we may discard
$m,n,q<\eta Y$ in any of the three positions at total cost
less than $\delta Y^2/4$. Subdivide the three remaining
intervals at dyadic endpoints and into pieces of length
at most $\eta^4Y$. This uses at most $K$ boxes.
On the congruence, $1\le r\le Y$ means $a<mn\le a+qY$.
The lower bound holds already. Any box crossing the upper
boundary has $|r-Y|\ll\eta^3Y$ at every contributing point.
By \eqref{eq:edge} all these boxes together cost less than
$\delta Y^2/4$. Thus an interior box has sum of modulus at
least $Y^2/K$.

Fix $b=(q,a)$, $b_1=(m,b)$, $b_2=b/b_1$ and set
\[
            m=b_1 m',\qquad n=b_2 n',\qquad q=bq'.
\]
The remaining conditions are precisely
\begin{equation}\label{eq:split}
      (m',b_2)=1,\qquad(q',a/b)=1,\qquad
                   m'n'\equiv a/b\bmod q'.
\end{equation}
Indeed $b\mid mn$ forces $b_2\mid n$ and the two gcd
conditions recover $b,b_1$. Choose a pair $b,b_1$ retaining
a lower bound $Y^2/K$. On the new dyads, whose lengths lie
between $Y/K$ and $Y$, apply Theorem~\ref{th:main} to
the rescaled weights with the interval and coprimality
conditions included. It follows that the sum with the
projection in place of the congruence has modulus at least
$Y^2/K$, after adjusting $K$. Its part on
$D\le\cond\chi<2D$ costs $O(Y^2/D)$ by \eqref{eq:ls}.
We can therefore keep conductors $d\le D_1$ for some
$D_1\le K$. There is no factor $\log Y$ in this step.
It matters when $\delta$ is fixed.

In both character sums open coprimality to $q'$ by
M\"obius inversion with divisors $l_1,l_2$. We may take
$l_1,l_2\le H$ for some $H\le K$. Indeed, using $Y/l_i$
to bound the numbers of multiples, and summing $1/\ph(q')$
on one dyad, the cost of the tail is
\[
   \ll Y^2D_1^2\!\!\sum_{\max(l_1,l_2)>H}
                   \frac1{l_1 l_2\ph(\lcm(l_1,l_2))}
               \ll Y^2 D_1^2 H^{-1/4}.
\]
For the last bound use $\ph(l)\gg\sqrt l$ and
$\lcm(l_1,l_2)\ge\max(l_1,l_2)$. Next expand
\[
      \frac1{\ph(q')}=\frac1{q'}\sum_{u\mid q'}
                                          \frac{\mu^2(u)}{\ph(u)}.
\]
We may keep $u\le U$ at cost $U\le K$, since the tail
after the preceding restrictions is
$O(Y^2D_1^2H^2\sum_{u>U}1/(u\ph(u)))
 \ll Y^2D_1^2 H^2 U^{-1/2}$.

For fixed small parameters and primitive character, the factors
multiplying the three original weights are now periodic with
periods at most $K$, apart from $1/q'$ and the intervals.
This includes the tests $d,l_1,l_2,u\mid q'$ and the two
coprimalities in \eqref{eq:split}. Expand on residue classes
and use partial summation on $q'$ to remove $1/q'$ at cost
$O(K/Y)$. There are at most $K$ terms after enlargement of
the bound. Thus some three progression sums of the weights
have product of absolute values at least $Y^3/K$. Each has
modulus at most $Y$, proving a lower bound $Y/K$ for each.
Rescale the progressions to the original variables and refine
the three moduli to their least common multiple. This costs
only a further factor bounded by a power of $K$. This proves
Theorem~\ref{th:inverse}.

For the density assertion in Section~\ref{sec:question},
subtract the three densities successively in the product of
the three indicators. If any of the three errors contributes
more than $o(Y^2)$ along a subsequence, apply the theorem
at some fixed $\delta>0$ there. Passing to a further
subsequence fixes the modulus and class and contradicts
the interval hypothesis on the centred factor. Divide by
\eqref{eq:total}.

\Needspace{34\baselineskip}
\subsect{Three prime entries}
We finish with Corollary~\ref{cor:three}. Write
$\theta_0(j)=(\log j)\ind_{j\ \mathrm{prime}}$ and take
$Z=Y(\log Y)^{-L}$ with $L>A+10$. By \eqref{eq:edge},
omitting any of $p_1,p_2,p_3$ below $Z$ is admissible
even after paying $(\log Y)^3$. Write $q=p_3$. Then
$q\nmid a$ for sufficiently large $Y$ and $p_1p_2>a$.

Apply Corollary~\ref{cor:sw} on dyads for $p_1,p_2$ with
the product cut $p_1p_2\le a+qY$ and weight
$\theta_0/\log Y$ on each variable. Condition \eqref{eq:sw}
follows from the Siegel--Walfisz theorem \cite[Chapter~5]{IK},
since for $h>1$ in the stated range no prime in these dyads
is divisible by $h$. The factors of $\log Y$ and the number
of dyads are absorbed by increasing the saving. Up to the
required error the sum becomes
\[
  \sum_{\substack{Z\le q\le Y\\ q\ \mathrm{prime}}}
       \frac{\log q}{q-1}
       \sum_{\substack{Z\le p_1,p_2\le Y\\p_1p_2\le qY+a\\
                         q\nmid p_1p_2}}
                                      \log p_1\log p_2 .
\]
Removing $q\nmid p_1p_2$ costs $O(Y(\log Y)^4)$ by setting
one prime equal to $q$. Replacing $q-1$ by $q$ costs
$O(Y^2(\log Y)^3/Z)$. Restore both lower intervals in the
inner sum at cost $O(ZY(\log Y)^4)$ after summation.
Moving the product boundary to $qY$ costs
$O_a(Y(\log Y)^4)$, by fixing $p_1$.

For every fixed $C$, the inner sum so obtained equals
\[
              qY(1+\log(Y/q))+O_C(Y^2(\log Y)^{-C})
\]
uniformly on the indicated range. Apply the prime number
theorem first up to $\min(Y,qY/p_1)$, then by partial
summation in $p_1$ against this monotone function. The
integral is the area computed in Section~\ref{sec:question}.
Finally, the prime number theorem with partial summation
gives
\[
      Y\sum_{\substack{Z\le q\le Y\\ q\ \mathrm{prime}}}
                 (\log q)(1+\log(Y/q))
        =Y\int_Z^Y(1+\log(Y/t))\dd t+O_A(Y^2(\log Y)^{-A}).
\]
Extending the integral to zero proves the weighted formula.
As usual, the constants from Siegel--Walfisz may be ineffective.

For the unweighted count take $A=6$ and put $R=\log Y$.
The same argument on $[Z,Y]$ gives, to within $O_a(Y^2/R^6)$,
\[
    \iiint_{\substack{Z\le x,y,t\le Y\\ xy\le tY}}
                     \frac{\dd x\dd y\dd t}
                       {t\log x\log y\log t}.
\]
Indeed the reciprocal logarithms on the truncated range are
bounded and monotone, so one can insert them by partial
summation in each variable. The prime number theorem applies
in $t$ also, since the inner integral before division by $t$
is nondecreasing. Set $(x,y,t)=Y(e^{-u},e^{-v},e^{-w})$.
After division by $Y^2/R^3$ the integrand is
\[
      e^{-u-v}\big(1+(u+v+w)/R+O((u+v+w)^2/R^2)\big)
\]
on $0\le u,v,w\le L\log R$, $w\le u+v$. The squared term
is integrable against the exponential on this cone, and the
upper cutoffs can be dropped in the first two integrals with
error $O(R^{-2})$. With $s=u+v$ the two coefficients are
$\int_0^\infty s^2 e^{-s}\dd s=2$ and
$\frac32\int_0^\infty s^3 e^{-s}\dd s=9$.

%% file: references.tex
\subsect{Acknowledgement}
I thank Runbo Li for suggesting the question about balanced
bilinear sums in a fixed residue class beyond the square root
with no restriction on the factorization of the modulus,
and for emphasizing the case of products of primes. His
correction of the counting argument in \cite{Column},
given in \cite[Lemma~4.3]{LiFixed}, brought to light
the related error in the argument here.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature search, programming
and internal reviews. No part is claimed to have been verified
and understood by a human. The supplementary files
\texttt{Powers.lean} and \texttt{powers-v2\_checks.py} address
selected algebraic identities, the count of pairs in
residue classes, the sum over $g$ and finite examples. They do
not verify the analytic estimates or the full theorems.

\medskip
\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup